\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\la}{\lambda}
\allowdisplaybreaks[1]
\author{Rui Hao}
\dedicatory{\upshape This is the first paper in the series \emph{Complex Geometry of Integers}.}
\date{}

\newcommand{\LL}{\mathcal L}
\newcommand{\KK}{\mathcal K}
\newcommand{\TT}{\mathcal T}
\newcommand{\p}{\partial}
\title[Differential independence of divisor series]{Joint differential independence and natural boundaries for dilates of higher divisor series}
\hypersetup{pdftitle={Joint differential independence and natural boundaries for dilates of higher divisor series},pdfauthor={Rui Hao}}
\begin{document}
\begin{abstract}
Let $\tau_\nu(n)$ count ordered factorizations of $n$ into $\nu$ positive
integers, and let $\LL_\nu$ be its ordinary generating function. We prove
joint differential algebraic independence of all $\LL_\nu(q^d)$ with
$\nu\ge2$, $d\ge1$. Each finite subfamily remains independent over the
meromorphic germ field at every primitive root of sufficiently large
prime order. Consequently every rational expression over $\C(q)$ that
genuinely involves the functions or their derivatives has the unit
circle as a natural boundary for meromorphic continuation. A shift on
factorially normalized coefficients separates dilates and reduces
arbitrary derivatives to finitely many residue classes at each order of growth.
\end{abstract}
\maketitle

\section{A local independence theorem}
For $|q|<1$ put
\[
 \LL_\nu(q)=\sum_{n\ge1}\tau_\nu(n)q^n
       =\sum_{n_1,\ldots,n_\nu\ge1}q^{n_1\cdots n_\nu},
 \qquad \p=q\,\frac{\dd}{\dd q}.
\]
The first two cases are $\LL_1(q)=q/(1-q)$ and
$\LL_2(q)=\sum_{n\ge1}q^n/(1-q^n)$. The second expression is a Lambert
series. In general, the Dirichlet generating function of the
coefficients is $\zeta(w)^\nu$. The integer $\nu$ counts factors, including
those equal to one.

\subsection*{Integer factorizations in the complex plane}
How much of the multiplication of positive integers can one read from
the boundary behaviour of a holomorphic function? Write
$q=\exp(2\pi\ii z)$ with $z=x+\ii y$ in the upper half-plane. The
coefficient $\tau_\nu(n)$ counts the ways to form the product $n$.
The position of $z$ determines how these products contribute to the sum
\[
 \LL_\nu(q^d)=\sum_{n\ge1}\tau_\nu(n)\,
          \e^{-2\pi dny}\e^{2\pi\ii dnx}.
\]
On the vertical line $x=a/P$, with $P$ an odd prime and $P\nmid ad$, the
phase distinguishes the residue classes of $n$ modulo $P$. For
instance, at $x=1/3$ and $d=1$, the products divisible by three have
phase $1$ and the other two classes have conjugate phases.
As $y$ decreases to zero, $q$ approaches the corresponding root of
unity radially. The local theorem below shows that even near one such
boundary point, the series with $P\nmid d$ and all their derivatives are algebraically
independent over the field of meromorphic germs.
The density of these points then gives a natural boundary on the
whole unit circle.

Write $\KK_\xi$ for the field of meromorphic germs in a full neighbourhood
of $\xi$. A relation over $\KK_\xi$ is tested on the intersection of such
a neighbourhood with the open unit disc. All assertions for infinite
families refer to every finite set of distinct indices.

\begin{theorem}\label{thm:local}
Let $P$ be an odd prime and $\xi$ any primitive $P$th root of unity. The family
\[
 \left\{\p^j\big(\LL_\nu(q^d)\big):
  \nu\ge2,\ d\ge1,\ P\nmid d,\ j\ge0\right\}
\]
is algebraically independent over $\KK_\xi$.
\end{theorem}

\begin{corollary}\label{cor:global}
All $\LL_\nu(q^d)$ with $\nu\ge2$ and $d\ge1$ are jointly differentially
algebraically independent over $\C(q)$. Every rational function over
$\C(q)$ in finitely many members of the derivative family that
depends on at least one of its indeterminates evaluates to a function
with no meromorphic continuation across any open arc of $|q|=1$.
\end{corollary}

\begin{proof}
Choose $P$ outside the prime divisors of the dilates in use. The change
between powers of $\p$ and ordinary derivatives is invertible over $\C(q)$.
For a rational expression $A/B$, independence ensures that its evaluated
denominator is not identically zero. A continuation with germ $H$ at $\xi$
would give the relation $A-HB=0$. If the polynomial $A-HB$ itself
vanished, comparing a nonzero coefficient of $B$ would imply $H\in\C(q)$
and $A/B$ would be constant in the indeterminates. This proves the
assertion at each allowed $\xi$. These roots are dense on the circle.
\end{proof}

For example,
\[
 \frac{\p\big(\LL_3(q^2)\big)-\LL_2(q)^2}
 {\LL_3(q^3)+\p^2\big(\LL_2(q^2)\big)}
\]
has a meromorphic natural boundary. Also, if $\beta(1)=0$ and
$\beta(n)=\tau_2(n)-2$ for $n\ge2$, then
$\sum_{n\ge1}\beta(n)q^n=\LL_2(q)-2q/(1-q)+q$.
All conclusions persist upon replacing $\LL_2$ by this series, since
each variable is translated by an element of the base field.

\subsection*{Background and method}
For additive twists of the shifted triple divisor function see
Fazzari \cite{Fazzari}. Dorigoni and Kleinschmidt \cite[Section 2]{DK}
study Lambert series at roots of unity, including the ordinary divisor
case. Helminen \cite[Proposition 3.7]{Helminen} states joint differential
independence for a family built from even-index divisor sums and MacMahon's
function. The weight-zero member is our $\LL_2(q)$. The theorem here
treats the entire collection of ordered-factor series, all their integer
dilates and local meromorphic coefficients at a dense set of boundary points.

The regular part of the radial expansion has factorial order $\nu-1$.
After division by the corresponding power of $n!$, its coefficients are
exact sums of exponentials. At a fixed order we isolate an infinite set
of frequencies contributed by a single maximal dilate. Taking shifts
makes this usable for all derivative orders. The coefficient argument
for nonlinear relations is related to the product calculus for factorially
divergent series developed in \cite{Borinsky}. Two features matter here.
Distinct factorial orders occur simultaneously, and a dominant frequency
at a given modulus can occur with both signs.

\section{An exact formula for the regular tail}
Write $\xi=\exp(2\pi\ii a/P)$ with $P\nmid a$ and set $q=\xi\e^{-t}$,
initially $t>0$. Put $D=t\,\dd/\dd t$. Fix $\nu,d$ as in
Theorem~\ref{thm:local}. For $\Re w>1$, grouping the factors by residue
class gives
\begin{equation}\label{eq:twist}
 Z_{\nu,d}(w)=\sum_{m\ge1}\tau_\nu(m)\xi^{dm}m^{-w}
 =P^{-\nu w}\sum_{b_1,\ldots,b_\nu=1}^P
  \xi^{d b_1\cdots b_\nu}\prod_{i=1}^\nu\zeta(w,b_i/P).
\end{equation}
This gives a meromorphic continuation with only a possible pole at $1$,
of order at most $\nu$. On fixed vertical strips away from the pole the
continued function has polynomial growth in $|\Im w|$, by Euler--Maclaurin
summation for each of the finitely many Hurwitz parameters
\cite[Section 25.11]{DLMF}.

Mellin inversion on $\Re w=2$ gives the integral of
$\Gamma(w) Z_{\nu,d}(w)(dt)^{-w}$ against $\dd w/(2\pi\ii)$.
Moving to $\Re w=-K-1/2$ yields
\begin{equation}\label{eq:asymp}
 \LL_\nu((\xi\e^{-t})^d)
 =t^{-1}U_{\nu,d}(\log t)+\sum_{n=0}^K c_{\nu,d,n}t^n
      +O_K(t^{K+1/2}),
 \qquad c_{\nu,d,n}=\frac{(-d)^n}{n!} Z_{\nu,d}(-n).
\end{equation}
Here $\deg U_{\nu,d}\le\nu-1$. Stirling's estimate gives the same
remainder bound after any fixed number of applications of $D$,
which insert powers of $-w$ into the integral.
Write $f_{\nu,d}=\sum_{n\ge0}c_{\nu,d,n}t^n$ as a formal series.

Set $s=\nu-1$ and $\la_\nu=-P^\nu/(2\pi\ii)^\nu$. For $n\ge1$ the
Bernoulli Fourier expansion \cite[Equations 25.11.14 and 24.8.3]{DLMF}
gives
\[
 \zeta(-n,x)=\frac{n!}{(2\pi\ii)^{n+1}}
          \sum_{l\in\Z\setminus\{0\}}\frac{\exp(2\pi\ii lx)}{l^{n+1}}
       \qquad(0<x\le1).
\]
Putting $m=l_1\cdots l_\nu$ with its sign retained, we obtain
\begin{align}
 \frac{c_{\nu,d,n}}{(n!)^s}
 &=\sum_{m\in\Z\setminus\{0\}} A_{\nu,d,m}(\la_\nu d/m)^n,
 \label{eq:atoms}\\
 A_{\nu,d,m}
 &=\frac{1}{m(2\pi\ii)^\nu}
  \sum_{l_1\cdots l_\nu=m}\ \sum_{\boldsymbol b\bmod P}
  \exp\left(\frac{2\pi\ii}{P}
   \left(ad b_1\cdots b_\nu+\sum_{i=1}^\nu l_ib_i\right)\right).
 \label{eq:A}
\end{align}
The outer sum in \eqref{eq:A} runs over signed integer factors. We have
$|A_{\nu,d,m}|\ll_{\nu,P}\tau_\nu(|m|)/|m|$, hence
$\sum_{m\ne0}|A_{\nu,d,m}|/|m|<\infty$.

\begin{lemma}\label{lem:nonvanish}
If $P\nmid m$, then $A_{\nu,d,m}\ne0$.
\end{lemma}
\begin{proof}
Change variables $y_i=l_ib_i$ modulo $P$. Each inner sum becomes the same.
Summing over $y_\nu$ first reduces it to
\[
 P\sum_{y_1\cdots y_{\nu-1}=-m/(ad)\bmod P}
       \exp\left(\frac{2\pi\ii}{P}\sum_{j<\nu}y_j\right).
\]
The sum following the factor $P$ has $(P-1)^{\nu-2}$ terms. A vanishing
sum of $P$th roots of unity with positive integral multiplicities must
have a multiple of $P$ terms. Indeed, on collecting the exponents modulo
$P$, the resulting polynomial of degree at most $P-1$ is divisible by
$1+x+\cdots+x^{P-1}$ over $\Q$. Evaluation at $1$ proves the claim.
Since $P\nmid(P-1)^{\nu-2}$, each inner sum is nonzero. All carry the
same prefactor in \eqref{eq:A}.
\end{proof}

\section{Dilates and derivatives}
Fix a finite set of dilates at a given $\nu$. For $s=\nu-1$ let
$\TT=t(D+1)^s$. If $[t^n]f=(n!)^s u_n$, then
$[t^n]\TT f=(n!)^s u_{n-1}$ with $u_{-1}=0$. Moreover
\[
 D^r\TT^\ell=t^\ell(D+\ell)^r\prod_{j=1}^{\ell}(D+j)^s.
\]
Thus the operators with $0\le\ell\le L$, $0\le r<s$ are an invertible
triangular change of basis from the powers of $D$ through order
$s(L+1)-1$, over $\KK=\C\{t\}[t^{-1}]$. We can enlarge any finite list
of derivatives to such a list. The residue range $0\le r<s$ will prevent
two different derivative orders from contributing the same leading power.

\begin{lemma}\label{lem:basis}
There is an invertible constant linear change of the list
$(\TT^\ell f_{\nu,d})_{d,0\le\ell\le L}$ into a list $(F_i)$ satisfying
\begin{equation}\label{eq:leading}
 [t^n]F_i=(n!)^s\la_i^n
    \left(a_i+(-1)^n b_i+O(\theta_i^n)\right),
 \qquad 0<\theta_i<1,\quad \la_i/\la_\nu>0.
\end{equation}
At any one value of $|\la_i|$ the vectors $(a_i,b_i)$ are linearly
independent.
\end{lemma}
\begin{proof}
For $n>L$ the shift $\TT^\ell$ multiplies the coefficient attached to a
frequency $\la$ in \eqref{eq:atoms} by $\la^{-\ell}$. Combine equal
signed frequencies. Consider a nonzero vector of polynomials $Q_d$ of
degree at most $L$ and choose the largest $d$ with $Q_d\ne0$. For every
positive $m$ coprime to $dP$, equality $d/m=d'/m'$ implies $d\mid d'$.
Thus among the active dilates only $d$ contributes to that frequency in
$\sum_{d'}Q_{d'}(\TT)f_{\nu,d'}$. Its coefficient is
\[
 A_{\nu,d,m}Q_d\big(m/(\la_\nu d)\big).
\]
Lemma~\ref{lem:nonvanish} and the finiteness of the roots of $Q_d$
show that the joint frequency map on the coefficient vectors is injective.

List the frequency moduli in decreasing order. There are finitely many
above any positive bound. At a given modulus the signed frequencies are a
pair $\la,-\la$ with $\la/\la_\nu>0$. Restrict their two coefficient
functionals to the common kernel of all earlier pairs and split off a
complement to the new kernel. On this complement the pair is injective.
The descending kernels eventually vanish, since they lie in a finite
dimensional space and their intersection is zero. Taking a basis of each
complement gives the desired change. The tail after the leading pair has
strictly smaller maximal modulus. Absolute convergence at $n=L+1$ bounds
it geometrically relative to $|\la|^n$, proving \eqref{eq:leading}.
\end{proof}

\section{A coefficient criterion at several factorial orders}
After applying Lemma~\ref{lem:basis} separately at each order, write
$s_i$ for the factorial order of $F_i$. Apply the same changes of basis
for each available $r$ to obtain $H_{i,r}=D^rF_i$.

\begin{proposition}\label{prop:criterion}
Suppose a finite list $F_i$ satisfies \eqref{eq:leading} with positive
integer orders $s_i$. Within each order and modulus let the chosen
$\la_i$ coincide and the corresponding pairs $(a_i,b_i)$ be linearly
independent. Then all $H_{i,r}$, $0\le r<s_i$, are algebraically
independent over $\KK$.
\end{proposition}
\begin{proof}
Assume a relation $Q(t,H)=0$ of minimal total degree in the variables
$Y_{i,r}$. We may clear poles so that the coefficients belong to $\C\{t\}$.
For each variable occurring in $Q$, its evaluated partial derivative
\[
 Q_{i,r}(t)=\frac{\partial Q}{\partial Y_{i,r}}(t,H)
\]
is nonzero by minimality and characteristic zero. Among the variables
appearing choose the largest order $s$, then the largest modulus $A$ at
that order. Denote the corresponding set of pairs by $J$ and their
common frequency by $\la$.

For any $B>0$ and all sufficiently large fixed $K$ we claim
\begin{equation}\label{eq:lin}
 [t^n]Q(t,H)=\sum_{(i,r)\in J}\sum_{0\le k<K}
     ([t^k]Q_{i,r})([t^{n-k}]H_{i,r})
       +O_K((n!)^s A^n n^{-B}).
\end{equation}
Treat each analytic coefficient of a monomial as an additional factor.
All factors satisfy the coefficient bound $C(m!)^s A^m(m+1)^R$ for a
common $R$. For smaller orders this follows because the spare factorial
absorbs any fixed exponential, including that of an analytic coefficient.
When $n>2K$ at most one index exceeds $n-K$. If such a factor belongs
to $J$, summing the remaining factors gives precisely the partial
derivative term, including its multiplicity. If it lies outside $J$ its
contribution is exponentially small after normalization.

Otherwise, with all indices at most $n-K$, their factorials have product
at most $(n-K)!K!$. This follows by transferring units from a smaller
positive index to a larger one until the cap is reached. With at most $M$
factors the number of choices is at most $(n+1)^M$. The normalized
contribution is $O_K(n^{M(R+1)-sK})$. This proves \eqref{eq:lin}.

Put $k_{i,r}=\ord_t Q_{i,r}$ and
$b_*=\max_{(i,r)\in J}(r-sk_{i,r})$. Take $B>|b_*|+1$ and then
$K$ sufficiently large to exceed all $k_{i,r}$. Since $0\le r<s$,
all maximizers have the same pair $(r,k_{i,r})=(r_0,k_0)$. Divide
\eqref{eq:lin} by $(n!)^s\la^n n^{b_*}$ and take $n$ even and odd in turn.
The coefficient of $D^rF_i$ is $n^r[t^n]F_i$ and
$(n-k)!/n!\sim n^{-k}$ for fixed $k$. Only the maximizers survive.
After cancelling $\la^{-k_0}$ we obtain both equations
\[
  \sum_{\text{maximizers }i}
   ([t^{k_0}]Q_{i,r_0})\big(a_i\pm(-1)^{k_0}b_i\big)=0.
\]
The independence of the two-component vectors forces each indicated
leading coefficient to vanish, a contradiction.
\end{proof}

\section{Passage to analytic functions}
\begin{proof}[Proof of Theorem~\ref{thm:local}]
In the local coordinate $q=\xi\e^{-t}$, the field $\KK_\xi$ identifies
with $\KK$ and $\p=-\dd/\dd t$. Powers of this operator and powers of
$D$ are related by invertible triangular transformations over $\KK$.
Suppose a nonzero polynomial relation holds. Enlarge the derivative lists
as in Section~3 and take the expansions \eqref{eq:asymp} to arbitrary
order. Each coefficient of the resulting Laurent expansion in $t$
is a polynomial in $\log t$, and all these polynomials must vanish.
Indeed a first nonzero polynomial, after removing its power of $t$,
cannot be cancelled by terms bounded by a positive power of $t$ times a
fixed power of $1+|\log t|$. The remainders in \eqref{eq:asymp} allow the
truncation order to be increased by any fixed amount needed for poles
and products.

Now use an indeterminate $u$ for $\log t$. The principal terms and their
$D$-derivatives are elements of $\KK[u]$, using $Du=1$. Translating the
polynomial variables by these elements is an automorphism over $\KK[u]$.
The resulting polynomial is nonzero. Some coefficient of a power of $u$
therefore gives a nonzero relation over $\KK$ between the formal
derivatives $D^j f_{\nu,d}$. The triangular transformations and
Lemma~\ref{lem:basis} carry it to a nonzero relation in the variables of
Proposition~\ref{prop:criterion}. The contradiction completes the proof.
\end{proof}

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research and proposed studying the arithmetic of integers through the geometry of the complex plane. In this paper that question leads to the study of ordered factorizations through the behaviour of divisor series near roots of unity.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, checks, organization and preparation of the English manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}